\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor,fancyhdr}
\usepackage[margin=1.04in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\definecolor{ink}{HTML}{182E43}
\definecolor{teal}{HTML}{10635E}
\definecolor{slate}{HTML}{455C6D}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={A sharp inequality for Brjuno sums with convex costs},pdfauthor={Joshua Wicoff},pdfkeywords={Brjuno functions, continued fractions, Gauss map, phase transitions}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink} A sharp inequality for Brjuno sums\\[3pt]with convex costs\par}
\vspace{4pt}
{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad
\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small
\lead{Abstract}For Brjuno sums with a positive convex cost diverging at zero, we bound the excess over the least fixed-point value by a weighted sum of absolute deviations from a linear function. The universal constant $\sqrt5-2$ is optimal. We characterize all minimizing orbits without smoothness assumptions. Strict convexity forces every minimizer to be a fixed point. For the $\sigma$-Brjuno functions this gives the complete equality cases in the phase-transition formula, including the two minimizers at every transition.
\par\endgroup

\sect{1}{An inequality along the Gauss orbit}
For irrational $x\in(0,1)$ set $x_0=x$, $x_{j+1}=T(x_j)$, where $T(x)=1/x-\lfloor 1/x\rfloor$.
Write $P_0=1$ and $P_j=x_0\cdots x_{j-1}$ for $j\ge1$. Given a finite convex function $\varphi:(0,1)\to(0,\infty)$ with $\varphi(z)\to\infty$ as $z\downarrow0$, define
\[
 B_\varphi(x)=\sum_{j=0}^\infty P_j\varphi(x_j).
\]
Allow $+\infty$ and assign that value at every rational in $[0,1]$. The fixed points of $T$ are $\eta_k=(\sqrt{k^2+4}-k)/2$ for $k\ge1$. Indeed $1/\eta_k=k+\eta_k$. Put
\[
 M=\min_{k\ge1}\frac{\varphi(\eta_k)}{1-\eta_k},
 \qquad D(z)=\varphi(z)-M(1-z).
\]
The quotients are the geometric sums $B_\varphi(\eta_k)$ and tend to infinity. Thus the minimum defining $M$ is attained.

\lead{Theorem 1}For every irrational $x\in(0,1)$,
\begin{equation}
 B_\varphi(x)-M\ \ge\ (\sqrt5-2)\sum_{j=0}^\infty P_j\,|D(x_j)|.
\end{equation}
The constant is best possible uniformly over the stated costs and points. The minimum of $B_\varphi$ is $M$. Its minimizers are exactly the irrational points whose entire forward orbit lies in the zero set of $D$. For strictly convex $\varphi$ these are precisely the fixed points with value $M$.

The classical logarithmic minimum and sufficient conditions for more general costs were studied by Balazard and Martin \cite[Propositions 6--7]{BM}. For power costs, Bakhtawar, Carminati and Marmi \cite[\S4]{BCM} use one-step and two-step quotients. The earlier Lean proof \cite{LTS} of their transition conjecture uses a one-step or two-step bound on each digit's branch. We strengthen this comparison by retaining an explicit fraction of the absolute deviation in each block.

\newpage
\sect{2}{Convexity and the sharp constant}
\lead{Proof of Theorem 1}Take two successive iterates $z$ and $y=T(z)$, let $k=\lfloor1/z\rfloor$, and put $\eta=\eta_k$. Subtracting $1/\eta=k+\eta$ from $1/z=k+y$ gives
\[
 z-\eta=-z\eta(y-\eta),\qquad
 \eta=\frac{z+z\eta\,y}{1+z\eta}.
\]
Consequently convexity of $D$ and the definition of $M$ give
\begin{equation}
 D(z)+z\eta D(y)\ \ge\ (1+z\eta)D(\eta)\ \ge\ 0 .
\end{equation}
If $D(z)<0$, write $a=-D(z)$ and $b=zD(y)$. Then $0<a\le\eta b$, so
\[
 D(z)+zD(y)=b-a\ \ge\ \frac{1-\eta}{1+\eta}(b+a)
 \ \ge\ (\sqrt5-2)\bigl(|D(z)|+z|D(y)|\bigr).
\]
Here $\eta\le\eta_1$ and $(1-\eta_1)/(1+\eta_1)=\sqrt5-2$.

Partition the orbit successively. Take a single term whenever $D(x_j)\ge0$ at the start of a block, and two terms otherwise. For a pair use the last inequality multiplied by $P_j$. For a singleton it holds with factor one. At each block boundary $N$ this yields
\[
 \sum_{j<N}P_j\varphi(x_j)-M(1-P_N)
 \ \ge\ (\sqrt5-2)\sum_{j<N} P_j|D(x_j)| ,
\]
since $P_j(1-x_j)=P_j-P_{j+1}$. Now $zy=y/(k+y)<1/2$, so $P_N\to0$. Both series of nonnegative terms have limits, possibly infinite. This proves (1).

For equality $B_\varphi(x)=M$, every $D(x_j)$ must vanish. Conversely if they all vanish, telescoping gives $B_\varphi(x)=M$. Under strict convexity, $D(z)=D(y)=0$ forces $z=y$ by (2), since the convex combination is strict for distinct points. This proves the description of minimizers.

\lead{Optimality}Let $\theta=\eta_1$, $y=1/(2+\theta)=\theta^2$ and $x=1/(1+y)$. The orbit is $x,y,\theta,\theta,\ldots$ with $y<\theta<x$. Write $w_+=\max(w,0)$ and take
\[
 \varphi(z)=1-z+\theta-z+(1/z-1/y)_++2(z-x)_+ .
\]
This convex cost diverges at zero and is at least $1+\theta-2x>0$, since $y>1/3$ and $\theta>1/2$. At every fixed point $\varphi(z)\ge1-z$, with equality at $\theta$, so $M=1$. On $[y,x]$ we have $D(z)=\theta-z$. Thus $-D(x)=x\theta D(y)>0$ and all later deviations after $y$ vanish. The two sides of (1) agree with positive right side.\fin

\newpage
\sect{3}{Minimizers and phase transitions}
\lead{An interval of zeros}Without strict convexity there can be uncountably many minimizing orbits. For example, let
\[
 \varphi(z)=1-z+(1/z-3)_++(z-3/4)_+.
\]
Here $M=1$ because $\varphi(z)\ge1-z$ and $\eta_1$ lies in $[1/3,3/4]$. The zero set of $D$ is this entire interval. An irrational with continued-fraction digits drawn from $\{1,2\}$ has every iterate greater than $1/3$, and therefore every iterate is less than $1/(1+1/3)=3/4$. Conversely a digit at least three forces an iterate below $1/3$. Thus these infinite binary choices of digits describe the minimizing set exactly.

\lead{Power costs}Write $B_\sigma$ for $B_\varphi$ with $\varphi(z)=z^{-1/\sigma}$ and $\sigma>0$. Put
\[
 V_n(\sigma)=B_\sigma(\eta_n)=\frac{\eta_n^{-1/\sigma}}{1-\eta_n}.
\]
Bakhtawar, Carminati and Marmi \cite[Theorems 1.1 and 1.6]{BCM} locate the minimum at $\eta_{n+1}$ for $\sigma=n$ and throughout a neighborhood of each positive integer $n$. Their Conjecture 1.5 predicts the minimum value between integers.

The proof credited to \texttt{@evnsnclr} by Left to Solve \cite{LTS}, dated 10 December 2026, already establishes the minimum-value assertion (1.4) of \cite{BCM} with the threshold (1.5). Its formal statement specifies points that attain the minimum. Here we determine the entire set, in particular ruling out additional minimizers at a transition. We include a direct comparison of the fixed values for completeness.

\lead{Theorem 2}Set $\tau_0=0$ and, for $n\ge1$, put
\[
 \tau_n=\frac{\log(\eta_n/\eta_{n+1})}
                  {\log((1-\eta_{n+1})/(1-\eta_n))}.
\]
Then $n-1<\tau_n<n$. For every $n\ge1$ the minimizers on $[0,1]$ are
\[
 \mathop{\rm argmin} B_\sigma =
 \begin{cases}
   \{\eta_n\} & \tau_{n-1}<\sigma<\tau_n,\\
   \{\eta_n,\eta_{n+1}\} & \sigma=\tau_n .
 \end{cases}
\]
The minimum in both lines is $V_n(\sigma)$. At $\tau_n$ it also equals $V_{n+1}(\sigma)$.

\newpage
\sect{4}{The order of the crossings}
\lead{Proof of Theorem 2}The cost $x^{-1/\sigma}$ is strictly convex and satisfies Theorem 1. We first determine the winning digit at an integer parameter by a direct comparison. Put $u_j=1/\eta_j=j+\eta_j$. These numbers strictly increase. At $\sigma=n$ write
\[
 L_n(u)=\log\frac{u^{1/n}}{1-1/u},\qquad
 L_n'(u)=\frac{u-n-1}{nu(u-1)}\qquad(u>1).
\]
Thus $L_n(u_j)=\log V_j(n)$. Only $u_n$ and $u_{n+1}$ can minimize this sequence, since they straddle $a=n+1$, the unique minimum point of $L_n$.

For $n\ge2$ their distances from $a$ satisfy
\[
 a-u_n=1-\eta_n>\tfrac12>\eta_{n+1}=u_{n+1}-a .
\]
For $0<t\le\eta_{n+1}$ the two derivatives have equal numerator in absolute value and the smaller denominator is on the left. Hence
\[
 L_n(u_n)-L_n(a)
 =\int_0^{1-\eta_n}-L_n'(a-t)\dd t
 >\int_0^{\eta_{n+1}} L_n'(a+t)\dd t
 = L_n(u_{n+1})-L_n(a).
\]
For $n=1$, we have $\eta_1>3/5$ and $2/5<\eta_2<1/2$. Therefore $\eta_2$ is closer to $1/2$ than $\eta_1$ is. Since $V_j(1)=1/(\eta_j(1-\eta_j))$, again the second candidate wins. Thus at every positive integer $n$ the unique winning digit is $n+1$.

For adjacent digits the logarithmic ratio is
\[
 \log\frac{V_n(\sigma)}{V_{n+1}(\sigma)}
 =\log\frac{1-\eta_{n+1}}{1-\eta_n}
 -\frac{1}{\sigma}\log\frac{\eta_n}{\eta_{n+1}} .
\]
This function increases strictly and vanishes at $\tau_n$. It is positive at $n$ and negative at $n-1$ for $n\ge2$. For $n=1$ use the limit $-\infty$ at $0^+$. This proves $n-1<\tau_n<n$.

The thresholds are consequently strictly ordered and unbounded. Between $\tau_{n-1}$ and $\tau_n$ the values strictly decrease up to digit $n$ and strictly increase thereafter. At $\tau_n$ only the adjacent comparison of $n$ with $n+1$ becomes equality. Theorem 1 now gives the full minimizing set.\fin

\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical argument, internal checks and manuscript. The proof has not been independently verified by a human.\par\endgroup
\begingroup\footnotesize
\renewcommand{\refname}\endgroup
\end{document}